\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Sharp Convergence Rate of the Pairwise Maximin Share Guarantee},
 pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\MMS}{\operatorname{MMS}}
\newcommand{\PoA}{\operatorname{PoA}}
\newcommand{\val}{\operatorname{val}}
\allowdisplaybreaks[1]

\title{The Sharp Convergence Rate of the\\ Pairwise Maximin Share Guarantee}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How much of an agent's maximin share does pairwise fairness guarantee? For indivisible goods with nonnegative additive
valuations, let $\rho_n$ be the worst-case fraction guaranteed by
pairwise maximin share fairness among $n$ agents. We prove that
$\rho_n-10/17=\Theta(n^{-\log_{10}4})$. The lower bound holds for
every population size. It requires only that removing any good the
agent values positively from a peer's bundle eliminates her envy of
that bundle. We compare the allocation with a maximin partition using
item weights whose variation near two critical values balances the
contributions of triples and sextuples. This balance determines the
exponent and matches the rate in a known family of allocations.
\end{abstract}


\section{Introduction}

An agent who divides the goods into $n$ bundles and chooses last
can secure the value of the least valuable bundle in her best
partition. This is her maximin share \citep{Budish2011}. Under
pairwise maximin share fairness (PMMS) \citep{Caragiannis2019},
she considers pooling her bundle with each peer's in turn. Her
allocation must be worth at least what she can secure by dividing
each pool in two and choosing last. With two agents this comparison
covers all the goods. How much does it guarantee in larger groups?

\citet[Propositions~3.4 and~4.3]{Amanatidis2018} obtained a $4/7$
guarantee for $n\ge4$ via envy-freeness up to any positively valued
good (EFX) and gave PMMS examples ruling out $0.5914$ for large $n$.
\citet[Theorems~3.5, 3.7 and~4.2]{Qin2026} established the sharp
population-independent guarantee of $10/17$ for both criteria.
The PMMS guarantee decreases weakly to this limit
\citep[Proposition~5.8]{Qin2026}.

We determine the order of the improvement over $10/17$ at each
population size. Qin's examples give an upper bound of order
$n^{-\log_{10}4}$. Our contribution is the matching lower bound,
even when only the agent under consideration satisfies EFX.
Thus receiving at most $10/17+\varepsilon$ times one's positive
maximin share under PMMS requires $\Omega(\varepsilon^{-\log_4 10})$
agents, however many goods are available.

We build on the item weights of \citet{Chen2013} for machine covering
and their use in fair division by \citet{Qin2026}. Normalize the
agent's bundle to value one. We cap the weight per unit of value so
that her bundle has weight at most $19/20$. If she can partition all
goods into parts worth $17/10-\delta$ each or more, the other bundles
must collectively make up the weight deficit. We bound
the weight discrepancy per bundle by $O(\delta^{\log_4 10})$. We first
exhibit the allocations that explain the two scales in this power.

\section{Model and result}

Let $M$ be a finite set of indivisible goods. Each agent
$i\in\{1,\ldots,n\}$ has a valuation $v_i(S)=\sum_{g\in S}v_i(g)$
with $v_i(g)\ge0$. For $k\ge1$ define
\[
 \mu_i(k,S)=\max_{(T_1,\ldots,T_k)}\min_{1\le j\le k}v_i(T_j),
 \qquad \MMS_i=\mu_i(n,M),
\]
where the maximum ranges over labelled partitions of $S$ allowing
empty parts. A complete allocation $A=(A_1,\ldots,A_n)$ is a partition
of $M$. It satisfies PMMS if
\[
 v_i(A_i)\ge\mu_i(2,A_i\cup A_j)\qquad(i\ne j).
\]
Let $\rho_n$ be the infimum of $v_i(A_i)/\MMS_i$ over all $n$-agent
instances, complete PMMS allocations and agents with $\MMS_i>0$.
Giving each agent one of $n$ identical unit goods shows that this
family is nonempty.

For a fixed agent $i$, the \emph{positive-good deletion condition} is
\begin{equation}\label{del}
 v_i(A_j\setminus\{g\})\le v_i(A_i)
 \qquad(j\ne i,\ g\in A_j,\ v_i(g)>0).
\end{equation}
This is EFX for $i$ under the positive-good convention. A violation
would make both $A_i\cup\{g\}$ and $A_j\setminus\{g\}$ worth more
than $A_i$ to $i$, contradicting PMMS. The converse fails. If $i$
holds two goods worth $1/2$ each and a peer holds two worth $3/5$
each to $i$, deletion removes envy, yet pairing one of each gives
two parts worth $11/10$ each.

Write
\[
 R=17/10,\qquad h=1/2,\qquad u=1/5,\qquad
 p=\log_4 10,\qquad \alpha=1/p=\log_{10}4.
\]
\begin{theorem}\label{main}
There are absolute constants $c,C>0$ with the following properties.
For every $n\ge1$, in every complete allocation, each agent $i$ with
$\MMS_i>0$ satisfying \eqref{del} receives
\begin{equation}\label{lower}
 \frac{v_i(A_i)}{\MMS_i}\ge\frac{10}{17}+c n^{-\alpha}.
\end{equation}
For every $n\ge126$ some complete PMMS allocation gives an agent with
positive maximin share at most $10/17+C n^{-\alpha}$ times that share.
Consequently,
\[
 \rho_n-\frac{10}{17}=\Theta(n^{-\log_{10}4}).
\]
\end{theorem}

\section{Matching allocations}\label{examples}

We present the seven-block construction of
\citet[Theorem~4.2]{Qin2026} in deviation coordinates. Its block
counts originate in \citet{Chen2013}.

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
Fix an integer $\ell\ge1$ and put
\[
 m=2(10^\ell-1),\qquad \Delta=\frac1{20(4^\ell-1)},\qquad
 q_j=10^{\ell-j}\quad(1\le j\le\ell).
\]
Set $t_1=\Delta$ and $t_{j+1}=4t_j+5\Delta$ for $j<\ell$.
Induction gives $t_j+\Delta=\frac23(4^j-1)\Delta$, so
$t_\ell+\Delta=1/30$. At level $j$ the focal agent $i$ sees
four positive item values
\[
 X_j=h+t_j,\quad Y_j=h-t_j,\quad
 U_j=u+t_j-\Delta,\quad V_j=u-t_j-\Delta.
\]
The recurrence gives
\begin{equation}\label{blocks}
\begin{aligned}
 X_j+Y_j&=1,\qquad U_1=u,\qquad V_\ell=1/6,\\
 U_{j+1}+4V_j&=1\quad(j<\ell),\\
 X_j+V_j&=Y_j+U_j=h+u-\Delta.
\end{aligned}
\end{equation}

\emph{One block.}
Take $m$ unit goods and $6q_j,12q_j,12q_j,6q_j$ goods of values
$X_j,Y_j,U_j,V_j$, respectively, at each level $j$. Group them as
shown below. The last column follows from \eqref{blocks} since
$X_j>Y_j$ and $U_{j+1}>V_j$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llc@{}}
\hline
Bundle & Multiplicity & After deleting a smallest good\\
\hline
$1,1$ & $m/2$ & $1$\\
$X_j,Y_j,Y_j$ & $6q_j$ per level & $1$\\
Six $U_1$ & $2q_1$ & $1$\\
One $U_{j+1}$ and five $V_j$ & $12q_{j+1}$ per $j<\ell$ & $1$\\
Six $V_\ell$ & $1$ & $5/6$\\
\hline
\end{tabular}
\end{center}
The fourth row uses every $V_j$ for $j<\ell$ because
$60q_{j+1}=6q_j$. It also uses all $U_j$ for $j>1$.
The remaining counts follow from $q_\ell=1$ and the table.
The number of bundles is
\[
 \frac m2+6\frac{10^\ell-1}{9}+2\cdot10^{\ell-1}
       +12\frac{10^{\ell-1}-1}{9}+1=m.
\]

\emph{Allocation and PMMS.}
Take seven blocks and an extra unit good. Replace the last bundle
of the first block by the extra good alone and assign it to $i$.
Move one displaced good to the last bundle of each other block.
Each of these six bundles now contains seven copies of $1/6$.
Assign one agent per bundle, giving $N_\ell=7m=14(10^\ell-1)$ agents.

Deleting a smallest good from any peer bundle leaves value one.
Thus every proper subset of a peer bundle is worth at most one to $i$.
In a bipartition of a peer bundle and the focal singleton, the side
without the singleton is either such a subset or the entire peer
bundle. In the latter case the other side is worth one. This proves
PMMS for $i$. Give each peer value one per good in her bundle and
zero elsewhere. She receives the full value to her of every pool
involving her, proving all remaining comparisons.

\emph{A lower bound on the maximin share.}
Regroup by original blocks. Pair each $X_j$ with a $V_j$ and each
$Y_j$ with a $U_j$. Each block yields $18\sum_j q_j=m$ pairs.
Adding a unit to each gives $m$ parts worth $R-\Delta$ by
\eqref{blocks}. This yields $N_\ell$ parts in total. Put the extra
unit anywhere, proving $\MMS_i\ge R-\Delta$.

\emph{Intermediate populations.}
For $n\ge N_1=126$ choose the largest $\ell$ with $N_\ell\le n$.
Give each of $n-N_\ell$ new agents a fresh singleton worth two
to $i$, retaining the same valuation rule for all peers. Against
each new singleton the focal two-way share is one. Thus PMMS
persists, and appending the new singletons as separate parts
preserves the bound on $\MMS_i$. Since $n<N_{\ell+1}<140\cdot10^\ell$,
$10^\alpha=4$ and $4^\ell-1\ge(3/4)4^\ell$, we have
\[
 \frac1{\MMS_i}-\frac1R
 \le\frac{\Delta}{R(R-\Delta)}
 \le\Delta\le\frac{4^{-\ell}}{15}
 \le\frac{140^\alpha}{15}n^{-\alpha}.
\]
This gives $C=140^\alpha/15$.
\end{proof}

\section{Comparing two partitions}

Fix $i$ satisfying the hypotheses of \eqref{lower} and let $s=v_i(A_i)$. If $s=0$,
\eqref{del} permits at most one positive good per peer, hence at
most $n-1$ in all, contrary to $\MMS_i>0$. Measure values in units
of $s$ and put $Q=\MMS_i/s$. Discard goods worth zero to $i$,
which can be restored arbitrarily.

Start with the allocation and a partition attaining $Q$. Remove
each empty or singleton peer bundle and its recipient in turn,
reducing the second partition by one part at each step. For an
empty bundle merge any two parts. For a singleton remove the part
containing its good and distribute the remaining goods of that part
among the survivors. At least one part survives since $i$ remains.
Neither operation decreases the minimum.

We now have two partitions of the same goods into $k\le n$ parts.
For multisets of values write $\val(B)=\sum_{x\in B}x$ and
$w(B)=\sum_{x\in B}w(x)$ for any item weight $w$.
In the allocation the focal bundle has value one and each peer
bundle $B$ has positive entries satisfying
\begin{equation}\label{peer}
 |B|\ge2,\qquad \val(B)-\min B\le1
\end{equation}
by \eqref{del}. Every remaining item is worth at most one, since a peer can
delete a different item. Each part of the second partition is
worth at least $Q$. Set $\beta=19/20$.

\begin{proposition}\label{prop}
There is an absolute $L\ge1$ such that for each $0\le\delta\le1/L$
some nonnegative weight $w$ on $[0,1]$ satisfies $w(x)\le\beta x$ and
\begin{align}
 w(B)&\le1+30L\delta^p &&\text{if $B$ satisfies \eqref{peer}},\label{avail}\\
 w(T)&\ge1-64L\delta^p &&\text{if $\val(T)\ge R-\delta$}.\label{need}
\end{align}
Here $B,T$ range over finite multisets in $[0,1]$.
\end{proposition}

\begin{proof}[Proof of \eqref{lower} given Proposition~\ref{prop}]
The focal bundle has weight at most $\beta$. If $Q\ge R-\delta$
for $0\le\delta\le1/L$, counting the same items in both partitions gives
\[
 k(1-64L\delta^p)\le\beta+(k-1)(1+30L\delta^p),
 \qquad \frac1{20}\le94Ln\delta^p.
\]
Taking $\delta=0$ rules out $Q\ge R$. Use $\delta=R-Q$ if
$R-Q\le1/L$ and $n^{-\alpha}\le1$ otherwise. Thus
\[
 R-Q\ge c_0 n^{-\alpha},\qquad
 c_0=\min\{1/L,(1880L)^{-1/p}\}.
\]
Since $0<Q<R$, we have
$s/\MMS_i-1/R=(R-Q)/(RQ)\ge(c_0/R^2)n^{-\alpha}$.
\end{proof}

\section{Equality cases for the reference weight}

We add a linear cap near zero to the weight of \citet{Chen2013}
used by \citet[Section~3]{Qin2026}. Define
\[
 w_0(x)=
 \begin{cases}
 \min\{\beta x,x/(1+x)\}, & 0\le x\le h,\\
 x/(2-x), & h<x\le2/3,\\
 1/2, & 2/3<x\le1.
 \end{cases}
\]
This continuous nondecreasing function is at most $\min\{\beta x,1/2\}$
and equals $\beta x$ up to $1/19$. Without the cap, a unit bundle
of $m\ge2$ equal goods would have weight $m/(m+1)$, leaving no
uniform deficit. We will modify $w_0$ only near $h$ and $u$.

\begin{lemma}\label{refpeer}
If $B$ satisfies \eqref{peer}, then $w_0(B)\le1$. Equality with
$h$ or $u$ present requires three copies of $h$ or six copies of $u$.
\end{lemma}
\begin{proof}
Let $m=\min B$. For $m\le1/3$, every entry satisfies
$w_0(x)\le x/(1+m)$. For $x\le h$ use $x\ge m$, with equality
requiring $x=m$. For $h<x\le2/3$ use $2-x\ge4/3\ge1+m$, with
equality throughout only at $x=2/3$, $m=1/3$. For $x>2/3$ use
$2x>1+m$. Summing gives the bound since $\val(B)\le1+m$.
Equality with $h$ or $u$ present thus forces $m=u$, every entry
equal to $u$ and total value $1+u$.

If $m>1/3$, there are at most three entries. Two have combined
weight at most one, strictly less if either is $h$ or $u$.
For three write $m\le x\le y$, so $x+y\le1$. If $y\le h$,
each weight is at most $1/3$, attained only at $h$. Otherwise
$m\le x<h<y<2/3$, so neither critical value occurs and
\[
 w_0(B)\le2w_0(x)+w_0(1-x)=\frac{2x+1-x}{1+x}=1.
\]
\end{proof}

\begin{lemma}\label{refpair}
A list in $[0,2/3]$ of sum $h+u=7/10$ has reference weight at least
$1/2$, with equality exactly when its positive entries are $h,u$.
\end{lemma}
\begin{proof}
On $[0,u]$, $w_0(x)\ge(5/6)x$, strictly in the interior.
If the maximum $q$ is at least $h$, the rest sum to at most $u$.
Since $x/(2-x)$ has derivative at least $8/9$ on $[h,2/3]$, the
weight is at least
\[
 \frac13+\frac89(q-h)+\frac56(h+u-q)=\frac12+\frac{q-h}{18}.
\]
Equality at $1/2$ requires $q=h$ and one other positive entry $u$.

For $q<h$, the chord of $x/(1+x)$ on $[u,h]$ gives
\[
 w_0(x)\ge\tfrac56 x-\tfrac5{18}\max\{x-u,0\}\qquad(0\le x\le h),
\]
strictly on $(u,h)$ by strict concavity. With at most one entry
above $u$, the sum of the excesses is less than $h-u$. With two
or more it is at most $h+u-2u=h-u$ and the chord bound is strict
on those entries. Thus the weight exceeds
$(5/6)(7/10)-(5/18)(3/10)=1/2$.
\end{proof}

\section{Choosing the power and extending the weight}

At target $R=1+h+u$, consider the triple $(h+t,h-t,h-t)$ for
small $t>0$. It meets \eqref{peer} with equality. A gain of $P(t)$
over $1/3$ at $h+t$ and a loss of $P(t)/2$ at $h-t$ preserve its
weight. To keep $(h+t,u-t)$ and $(h-t,u+t)$ at weight $1/2$ each,
we then need a loss of $P(t)$ at $u-t$ and a gain of $P(t)/2$ at
$u+t$. The sextuple with one $u+4t$ and five $u-t$ also meets
\eqref{peer} with equality. Its weight stays one exactly when
\[
 P(4t)/2=5P(t).
\]
For a power this gives $4^p=10$, the same relation between deviations
and multiplicities as in Section~\ref{examples}.

For $L\ge1$ and $0\le\delta\le1/L$ set
\[
 P(t)=Lt^p\quad(t\ge0),\qquad a=2\delta/3,\qquad b=5\delta/3.
\]
The identities $a+\delta=b$ and $4a=b+\delta$ align the power arguments
for pairs of sum $h+u-\delta$. To return to the reference weight
away from $h,u$, extend $P$ along tangents of slope $\lambda>0$.
Put
\[
 r_\lambda=\left(\frac{\lambda}{pL}\right)^{1/(p-1)},\qquad
 H_\lambda(t)=
 \begin{cases}
 P(t),&0\le t\le r_\lambda,\\
 P(r_\lambda)+\lambda(t-r_\lambda),&t>r_\lambda.
 \end{cases}
\]
Since $H_\lambda'=\min\{P',\lambda\}$, $H_\lambda$ is convex,
increasing, $\lambda$-Lipschitz, bounded above by $P$ and
nondecreasing in $\lambda$. On the linear branch,
\begin{equation}\label{line}
 H_\lambda(t)=\lambda t-\lambda(1-1/p)r_\lambda\ge(\lambda/p)t.
\end{equation}
Use $H=H_{2/3}$ and $J=H_{3/4}$. For $0\le t\le\eta=1/100$ put
\[
 d(t)=\frac{t}{(3/2)(3/2-t)},\quad
 f(t)=\frac{t}{(6/5)(6/5-t)},\quad
 g(t)=\frac{t}{(6/5)(6/5+t)}.
\]
These give the reference differences
\[
\begin{aligned}
 w_0(h-t)&=\tfrac13-d(t), & w_0(h+t)&=\tfrac13+2d(t),\\
 w_0(u-t)&=\tfrac16-f(t), & w_0(u+t)&=\tfrac16+g(t).
\end{aligned}
\]
Replace these differences by
\begin{equation}\label{diff}
\begin{aligned}
 D(t)&=\min\{d(t),P(t+b)/2\},\\
 F(t)&=\min\{f(t),J(t+a)\},\\
 G(t)&=\min\{g(t),5H(t/4+a)\}.
\end{aligned}
\end{equation}
Our weight $w=w_{L,\delta}$ agrees with $w_0$ outside the two
closed intervals of radius $\eta$ about $h,u$. Inside, set
\[
\begin{aligned}
 w(h-t)&=\tfrac13-D(t), & w(h+t)&=\tfrac13+2D(t),\\
 w(u-t)&=\tfrac16-F(t), & w(u+t)&=\tfrac16+G(t).
\end{aligned}
\]

\begin{lemma}\label{regular}
For all sufficiently large $L$, uniformly in $0\le\delta\le1/L$,
$w$ is continuous and nondecreasing on $[0,1]$ and $5/6$-Lipschitz
on $[u-\eta,u+\eta]$. Moreover,
\begin{equation}\label{bounds}
\begin{aligned}
 0\le w(x)&\le\beta x &&(0\le x\le1),\\
 w(x)&\ge(3/5)x &&(0\le x\le2/3),\\
 w(x)&=1/2 &&(2/3\le x\le1).
\end{aligned}
\end{equation}
As $L\to\infty$, $w\to w_0$ uniformly in $x,\delta$, with exact
agreement eventually outside any fixed neighborhoods of $h,u$.
\end{lemma}
\begin{proof}
The denominators give
\begin{equation}\label{slopes}
 \tfrac49 t\le d(t)\le\tfrac9{20}t,\quad
 \tfrac23 t\le f(t)\le\tfrac{71}{100}t,\quad
 \tfrac35 t\le g(t)\le\tfrac7{10}t.
\end{equation}
On any $[\varepsilon,\eta]$ with $0<\varepsilon<\eta$, $P(t)/2$
tends uniformly to infinity. By \eqref{line}, as $r_\lambda\to0$,
$J(t)\to(3/4)t$ and $5H(t/4)\to(5/6)t$ uniformly there. These
slopes exceed the upper bounds for $f(t)/t,g(t)/t$ in \eqref{slopes}.
Since the shifts are nonnegative, all minima in \eqref{diff} thus
select the reference terms throughout $[\varepsilon,\eta]$ for large
$L$. For $t\le\varepsilon$ every weight changes by at most
$\varepsilon$ by \eqref{slopes}. This proves both convergence claims.
The minima are continuous, nondecreasing and vanish at zero, and
agreement at the outer endpoints gives continuity and monotonicity
globally.

Outside the intervals use $w_0(x)\ge(2/3)x$ up to $2/3$.
For centers $z=h,u$, respectively, \eqref{slopes} places $w$ in
\[
 [\tfrac13-\tfrac9{20}\eta,\tfrac13+\tfrac9{10}\eta],
 \qquad [\tfrac16-\tfrac{71}{100}\eta,\tfrac16+\tfrac7{10}\eta].
\]
Each lies in $[(3/5)(z+\eta),\beta(z-\eta)]$, proving \eqref{bounds}.
Finally $f',g'\le(6/5-\eta)^{-2}<3/4$. The other terms defining
$F,G$ have slopes at most $3/4,5/6$, respectively. A minimum
preserves a common Lipschitz bound, and the pieces join at $u$.
\end{proof}

\section{Uniform bounds for the two partitions}

\begin{lemma}\label{available}
For all sufficiently large $L$ and every $0\le\delta\le1/L$,
$w$ satisfies \eqref{avail}.
\end{lemma}
\begin{proof}
First take a triple entirely within distance $\eta$ of $h$.
If its maximum is at most $h$, its weight is at most one.
If the maximum is $h+t>h$, \eqref{peer} bounds the other entries
by $h-t$. The weight is at most $w(h+t)+2w(h-t)=1$.

Now take six entries within distance $\eta$ of $u$. If none exceeds
$u$, the conclusion follows. Otherwise write those above $u$ as
$u+s_\nu$ for $1\le\nu\le j$, and the rest as $u-t_i$ with
$t_1\ge\cdots\ge t_m\ge0$, $m=6-j$. The five largest sum to at
most $5u$, so $2\le m\le5$ and
\[
 S=\sum_{\nu=1}^j s_\nu\le\sum_{i=2}^m t_i\le(m-1)t_1.
\]
Thus $t_1\ge S/4$ and $\sum_i t_i\ge5S/4$.

Put $K(t)=H(t+a)-H(a)$. The smaller slope $2/3$ ensures
$K(t)\le(2/3)t\le f(t)$ on $[0,\eta]$. Also $K(t)\le J(t+a)$,
so $F(t)\ge K(t)$. Pad the $t_i$ with zeros to length five.
Since $K$ is increasing and convex with $K(0)=0$, Jensen's
inequality bounds the losses by
\[
 \sum_{i=1}^m F(t_i)\ge5K\left(\frac15\sum_{i=1}^m t_i\right)
 \ge5K(S/4).
\]
The nondecreasing derivative gives $K(x+y)-K(x)\ge K(y)-K(0)$
for $x,y\ge0$. This superadditivity bounds the gains by
\[
 \sum_{\nu=1}^j G(s_\nu)
 \le5\sum_{\nu=1}^j K(s_\nu/4)+5jH(a)
 \le5K(S/4)+5jH(a).
\]
Hence $w(B)-1\le5jH(a)\le30L\delta^p$ since $H\le P$ and $a\le\delta$.

To see that these cases suffice, suppose \eqref{avail} fails along a sequence $L\to\infty$ with allowed
$\delta$. Each violating bundle then satisfies
\[
 1<w(B)\le\beta\val(B)\le\beta(1+\min B).
\]
Thus $\min B>1/19$ and $(|B|-1)\min B\le1$ bounds its length.
Sort the entries and take a subsequence of fixed length converging
coordinatewise in $[0,1]$. By Lemma~\ref{refpeer} each bundle has
an entry with $w(x)\ne w_0(x)$. Fix its index on a further
subsequence. Its limit is $h$ or $u$ by Lemma~\ref{regular}.
The limiting bundle satisfies \eqref{peer} and has reference weight
at least one by uniform convergence and continuity. Lemma~\ref{refpeer}
forces three copies of $h$ or six copies of $u$. Eventually one of
the local estimates applies, a contradiction.
\end{proof}

\begin{lemma}\label{pair}
If $|x-h|,|y-u|\le\eta$ and $x+y=h+u-\delta$, then
$w(x)+w(y)\ge1/2-64L\delta^p$.
\end{lemma}
\begin{proof}
For $x=h+t$ with $t\ge0$, we have $y=u-t-\delta$. Since
$a+\delta=b$, the loss $F(t+\delta)$ is at most $J(t+b)$.
By \eqref{slopes},
\[
 J(t+b)\le P(t+b),\qquad
 J(t+b)\le(3/4)t+J(b)\le2d(t)+P(b).
\]
Hence $F(t+\delta)\le2D(t)+P(b)$.

For $x=h-t$ with $0\le t\le\delta$, we have $y=u-(\delta-t)$.
The total loss $D(t)+F(\delta-t)$ is at most $P(\delta+b)/2+P(b)$.

Finally let $y=u+s$ with $s\ge0$, so $x=h-(s+\delta)$.
Compare $D(s+\delta)$ with both terms defining $G(s)$. Put
$z=s/4+a$. If $z\le r_{2/3}$, then $4^p=10$ and $4a=b+\delta$ give
\[
 5H(z)=5P(z)=P(s+4a)/2=P(s+\delta+b)/2\ge D(s+\delta).
\]
If $z>r_{2/3}$, use $p<5/3$, which follows from $10^3<4^5$. By \eqref{line}
and \eqref{slopes},
\[
 5H(z)\ge\frac{10}{3p}z\ge2z
 =\frac{s+4a}{2}\ge d(s+\delta)\ge D(s+\delta).
\]
For the other term, when $s\ge5\delta$ we have
\[
 D(s+\delta)\le(9/20)(s+\delta)\le(27/50)s\le g(s).
\]
When $s<5\delta$, the loss alone is at most $P(8\delta)/2$
because $s+\delta+b\le8\delta$. All errors are at most
$64L\delta^p$ since $1<p<2$ and $b\le2\delta$.
\end{proof}

\begin{lemma}\label{required}
For all sufficiently large $L$ and every $0\le\delta\le1/L$,
$w$ satisfies \eqref{need}.
\end{lemma}
\begin{proof}
Take $1/L<1/30$ and $\val(T)\ge R-\delta$. If all entries are at
most $2/3$, \eqref{bounds} gives $w(T)\ge(3/5)(R-\delta)>1$.
If at least two exceed $2/3$, they already contribute one.
With exactly one such entry, it contributes $1/2$ and has value at
most one. Reduce the remaining entries to total $h+u-\delta$.
Monotonicity ensures that weight cannot increase.

Whenever two remaining entries are at most $1/20$, merge them into
their sum. Each has weight $\beta$ times its value, so the global
cap prevents any increase. The merged entry is at most $1/10$.
The resulting list lies in $[0,2/3]$, sums to at most $7/10$ and
has at most one entry at most $1/20$, hence length at most 15.

If \eqref{need} failed for arbitrarily large $L$, the reduced lists
would have weight below $1/2-64L\delta^p$. Along a sequence
$L\to\infty$, sort them in decreasing order and take a convergent
subsequence of fixed length. Since $\delta\to0$, the limit has sum
$h+u$ and by Lemma~\ref{regular} reference weight at most $1/2$.
Lemma~\ref{refpair} forces the first two entries $x,y$ to converge
to $h,u$ respectively and the remaining sum $e$ to tend to zero.

Eventually $e\le1/20$, $|x-h|\le\eta$ and both $y,y+e$ are within
$\eta$ of $u$. The tail has weight $\beta e$. Since $\beta>5/6$,
Lemma~\ref{regular} and then Lemma~\ref{pair} give
\[
 w(x)+w(y)+\beta e\ge w(x)+w(y+e)\ge1/2-64L\delta^p,
\]
using $x+y+e=h+u-\delta$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop}]
Fix a single $L$ large enough for Lemmas~\ref{regular},
\ref{available} and~\ref{required}. Their bounds hold simultaneously
for all $0\le\delta\le1/L$, independently of the numbers of agents
and goods.
\end{proof}

\section{Consequences and discussion}

Theorem~\ref{main} gives the same rate for the worst-case EFX
guarantee. This remains true if deletion is required even for goods of zero value to the evaluating
agent. Indeed, the lower bound uses only \eqref{del}, and the examples
satisfy the stronger convention. Every good has positive focal value
and every peer values all goods outside her bundle at zero.

The rate also applies to the machine-covering game studied by \citet{Chen2013}.
Each job of positive size chooses one of $n$ identical machines and
pays its machine's total load. At a pure Nash equilibrium no job can
reduce its cost by moving alone. The cover is the minimum load.
Let $\PoA_n$ be the supremum of optimal cover divided by equilibrium
cover over instances and pure equilibria of positive cover.

\begin{corollary}
$17/10-\PoA_n=\Theta(n^{-\alpha})$.
\end{corollary}
\begin{proof}
Following the correspondence in \citet[Proposition~5.2]{Qin2026},
fix a least-loaded machine of load $s>0$ in equilibrium.
A job of size $x$ on another machine of load $b$ could move there,
so $b\le s+x$. Thus the least-loaded machine satisfies \eqref{del}
with job sizes as values. Its maximin share is the optimal cover.
Theorem~\ref{main} gives
\[
 R-\PoA_n\ge R-\frac1{1/R+c n^{-\alpha}}
 =\frac{R^2 c n^{-\alpha}}{1+Rc n^{-\alpha}}.
\]
Conversely, take the focal values in Section~\ref{examples} as job
sizes and the allocated bundles as machines. The focal load is one.
Every other load is at least one, and removing any job from its
machine leaves load at most one, including for the added singletons.
Hence no job gains by moving. The exhibited partition has cover at
least $R-\Delta$, so $R-\PoA_n\le\Delta\le Cn^{-\alpha}$ for $n\ge126$.
\end{proof}

Compactness gives an absolute lower constant $c$ without specifying
its numerical value. The bounds leave open whether $n^\alpha(\rho_n-10/17)$ converges.

\bibliographystyle{plainnat}
\bibliography{refs}
\end{document}